\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Hc}{\mathcal H}
\newcommand{\Cc}{\mathcal C}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\hypersetup{pdftitle={The derivative of the Frobenius error and congruences for Franel sums modulo the fourth power of a prime},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[The derivative of the Frobenius error]{The derivative of the Frobenius error and congruences for Franel sums modulo the fourth power of a prime}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
A single differential equation describes the first Frobenius error for the square of a period in Gauss transformations, a K3 section and three Franel series. In the Franel case, we determine the constant by reflecting the recurrence about a singular point. We prove that the first relevant quadratic polynomial always has degree two. An isometry of the disk reduces lifting to arbitrary precision to solving $y^2=s$.
\end{abstract}
\maketitle
\section{The arithmetic result}
Let $p>3$ be a prime, let $h=(p-1)/2$ and let $\chi$ be the quadratic character of $\Fp$, extended by $\chi(0)=0$. For $z\in\Zp$ we write $\chi(z)$ for the character of its reduction and take its representative in $\{0,\pm1\}$. We use $\mathcal B=\{0,4,36\}$, $\Delta(x)=x(x-4)(x-36)$ and $t_b=x-b$. Set
\[
 f_n=\sum_{j=0}^n\binom nj^3,\quad
 U_{b,n}=\sum_{j=0}^n\binom nj(1-b/4)^{n-j}f_j,\qquad
 F_b(x)=\sum_{n=0}^{p-1}a_{b,n}t_b^{-n},\quad a_{b,n}=\binom{2n}n U_{b,n}.
\]
With $w=(8,-9,1)$ in the order of $\mathcal B$, for $d\in\Zp$ such that $\Delta(d)$ is a unit, set
\[
 T_b(d)=\chi(d(d-b))F_b(d),\qquad
 \Cc(d)=\sum_b w_b(d-b)T_b(d),\qquad H=F_0(d)\bmod p.
\]
The characters are constant on $d+p\Zp$. We parametrize the disk by $x=d+pv$, $v\in\Zp$. We write $\Zp\langle v\rangle$ for the ring of power series with coefficients in $\Zp$ tending to zero in the $p$-adic norm. Congruences of series hold coefficientwise. For $g$ as in the theorem, $C$ and $B$ denote the reductions of $g(0)$ and $g'(0)$.

\begin{thm}\label{main}
We always have $\Cc(x)\in p^2\Zp$. If $H=0$ and $p^3\nmid\Cc(d)$, the valuation is two throughout the disk. In the remaining cases we have, as a restricted series in $v$,
\[
 g(v):=\frac{\Cc(d+pv)}{p^e}\in\Zp\langle v\rangle,\qquad
 g(v)\equiv Av^2+Bv+C\pmod p ,
\]
where
\[
 \boxed{\displaystyle
 (e,A)=
 \begin{cases}
 (2,\ 432H/\Delta(d))& H\ne0,\\[2pt]
 (3,\ 864\chi((d-4)(d-36))/\Delta(d))& H=0,\quad p^3\mid\Cc(d).
 \end{cases}}
\]
In particular, $A\ne0$ in both cases. The function $\Cc$ has at most two exact zeros in the disk, counted with multiplicity.
\end{thm}
The criterion in \cite[\S{}9]{PG02} expresses the second quadratic coefficient in terms of derivatives of two sums. Here we evaluate it without computing either sum. Proposition~\ref{normal} covers even the double roots of the reduction. The proof of the formula for $A$ starts from the recurrences and assumes no classification of the lifts.

\textbf{Two different scales.}
In the first row we test whether the original sum is divisible by $p^3$ by removing the common factor $p^2$ and reducing the quotient modulo the prime. In the second row the entire disk gives divisibility by $p^3$, and the question is which digits give divisibility by $p^4$. For example, with $p=29$ and $d=13$ we obtain $H=0$ and $g(v)\equiv28v^2+v+23$. The character $\chi(9\cdot(-23))=1$ and $\Delta(13)\equiv6\bmod29$ give the coefficient $28$. The two admissible digits are $11$ and $19$.

\section{An equation for the square of a period}
In this section we reduce rational functions over $\Zp[x]$ after inverting all polynomials with nonzero reduction. If $R_1\equiv R_0\bmod p$, set $D=(R_1-R_0)/p\bmod p$ and $\Hc=R_0\bmod p$, with $\Hc\ne0$ as a rational function. For $\lambda,\delta\in\Fp(x)$ and a formal root $P^2=\delta$ we consider the equation
\begin{equation}\label{eq:common}
 \boxed{\displaystyle
 D'-\frac{\Hc'}{\Hc}D-\lambda\Hc=-\delta^h\lambda^p.}
\end{equation}
This is an identity of rational functions in characteristic $p$. Writing $-(P\lambda)^p/P$ explains the exponent $h$. We need not choose a root of $\delta$.

\begin{lem}\label{simple}
If \eqref{eq:common} holds and $r$ is a double root of $\Hc$ in the algebraic closure at which $D,\lambda,\delta$ are regular, then
\[
 D(r)=0,\qquad D'(r)=\delta(r)^h\lambda(r)^p.
\]
\end{lem}
\begin{proof}
The polar part of $\Hc'/\Hc$ at $r$ is $2/(x-r)$. Regularity of the right-hand side forces $D(r)=0$. The constant term of the left-hand side is then $D'(r)-2D'(r)=-D'(r)$.
\end{proof}

\textbf{Gauss and Landen.}
Let $U$ be the truncation of the initial period, $L$ the truncation of the transformed period including the Frobenius factor, and $D_1=(L-U)/p\bmod p$. For the seven transformations of \cite{PG03}, under the hypotheses of the comparison theorem in that paper, we have
\begin{equation}\label{eq:wr}
 P(UD_1'-U'D_1)-P\ell U^2=-(P\ell)^p,\qquad
 \ell=\mu'/\mu .
\end{equation}
Here $\mu$ is the multiplier of the full period and $P=N\varphi(1-\varphi)/\varphi'$ for the initial argument $\varphi$ of order $N$. For $R_0=U^2$, $R_1=L^2$, we obtain $D=2UD_1$ modulo $p$. Substitution in \eqref{eq:wr} gives \eqref{eq:common} with $\Hc=U^2$, $\lambda=2\ell$, $\delta=P^2$. For Landen, $\varphi=t^2$, $\mu=1+t$ and $P=t(1-t^2)$. By \eqref{eq:wr}, at each zero of $U$ with $P(t)\ne0$ we have $P U'D_1=(P\ell)^p$ and hence $D'(t)=2[t(1-t)]^p/P(t)$.

\textbf{The K3 period.}
The comparison in \cite{PG04} concerns $F(z)={}_2F_1(1/2,1/2;1;z)$ and
\[{}_2F_1(1/4,3/4;1;4z/(1+z)^2)=\sqrt{1+z}\,F(z).\]
The proof of the Wronskian identity in \cite{PG03} allows different signatures on the two sides. We apply Lemma 2 of that paper separately to each signature, and here $P=\mu^2\psi(1-\psi)/\psi'$ equals $z(1-z)$ for $\psi=4z/(1+z)^2$. Sun's Clausen congruence \cite[Theorem 4.1]{sun} identifies the K3 truncation, with the normalization of \cite{PG04}, with the square on the target side modulo $p^2$. Thus $\lambda=1/(1+z)$ and, at a double root $r$ of $\Hc$ outside $0,1,-1$, the lemma gives \[D'(r)=[r(1-r)]^{p-1}/(1+r)^p.\]
Analytic precedents for the relation between symmetric squares and K3 periods appear in \cite{sym}.

\textbf{What changes in the Franel case.}
In both examples the third-order solution is given as a square and the factor $\delta$ is the square of a rational function. In the Franel case we shall use $\delta=\Delta$ of degree three. Section 3 studies a quadratic identity relating the solution to its first two derivatives. Taking the difference of this identity on two branches gives the same equation \eqref{eq:common} in Section 4. Normalizing the constant requires an additional local argument.

\section{A differential invariant for Franel sums}
From now on $H_b=t_b^hF_b$. The three functions $H_b$ reduce to the same monic polynomial $\Hc$ of degree $h$. Indeed, let $\mathcal A$ be the linear functional defined by $\mathcal A(X^j)=U_{0,j}$. Composing binomial transforms gives $U_{b,n}=\mathcal A((X-b/4)^n)$. Since $\binom{2n}n=(-4)^n\binom{-1/2}n$, we obtain
\[
 H_b\equiv\mathcal A((x-4X)^h)=\Hc(x)\pmod p.
\]
In particular $H=\chi(d)\Hc(d)$.

\begin{lem}\label{invariant}
With $Y_b=t_b^{-1/2}F_b$ and derivatives taken with respect to $x$, we have
\[
 I(Y_b)=\Delta(2Y_bY_b''-Y_b'^2)+\Delta'Y_bY_b'
                +(x/4-2)Y_b^2\equiv0\pmod{p^2}.
\]
Every zero of $\Hc$ outside $\Delta=0$ has multiplicity two. If $\Hc(d)=0\bmod p$ at an admissible point, then $H_b(d)\equiv0\bmod p^2$.
\end{lem}
\begin{proof}
We reproduce the differential argument of \cite{PG02} to make the hypotheses precise. Zagier's recurrences \cite{gor}, with $(A_b,K_b,C_b)=(10,3,9),(7,2,-8),(-17,-6,72)$, are
\[
 n^2 U_{b,n}=(A_b n(n-1)+K_b) U_{b,n-1}-C_b(n-1)^2 U_{b,n-2}
\]
with $U_{b,-1}=0$. They also follow from the Franel recurrence by replacing its series $f(z)$ with $f(z/(1-cz))/(1-cz)$, $c=1-b/4$. Since $\Delta=t_b^3-4A_bt_b^2+16C_bt_b$, substitution of $t_b^{-n-1/2}$ shows that the infinite series for $Y_b$ satisfies
\[
 \mathcal L Y=0,\quad
 \mathcal L=\Delta\partial^3+\tfrac32\Delta'\partial^2+
                      (13x/4-42)\partial+1/8 .
\]
In the truncated series the two remaining terms are multiples of $p^3a_{b,p}$ and $p a_{b,p-1}$, both zero modulo $p^2$. More explicitly, at index $n$ we set the following expression equal to zero
\[
 n^3a_{b,n}-2(2n-1)(A_bn(n-1)+K_b)a_{b,n-1}
 +4C_b(n-1)(2n-1)(2n-3)a_{b,n-2}.
\]
For $n=p$ the first term is missing, and for $n=p+1$ only the last one remains. In the latter case the binomial coefficient $\binom{2p-2}{p-1}$ supplies the second factor $p$.

Now $I'=2Y\mathcal L Y$. For the infinite series in characteristic zero, $I$ is constant and its constant coefficient is $5/4-3/2+1/4=0$. For the truncation, $I$ contains only powers of $t_b$ between $-2p$ and $0$. After differentiation only $0,-p,-2p$ remain to be checked. The constant term is unchanged. In degree $-p$ the only contribution lost is that of the pairs $(0,p),(p,0)$ to the highest-degree terms in the coefficients of $I$. For exponents $-1/2$ and $-p-1/2$ this contribution is $2p^2a_{b,p}$. The lowest term contains $a_{b,p-1}^2$, also divisible by $p^2$.

In an extension obtained by adjoining the root of $t_b$, multiplication by $t_b^{p/2}$ commutes modulo $p$ with differentiation. Since $H_b=t_b^{p/2}Y_b$, we obtain $I(\Hc)=\mathcal L\Hc=0$ in $\Fp[x]$. The first equality rules out simple roots outside $\Delta=0$. The second rules out order $m\ge3$, since $m\le h<p$ and $m(m-1)(m-2)\ne0$. At a lift of a regular root, $Y_b,Y_b'$ vanish modulo $p$ and $Y_b''$ is a unit. This leaves $2\Delta Y_bY_b''\equiv0\bmod p^2$, as claimed.
\end{proof}

\section{\texorpdfstring{Determining the constant at \(x=4\)}{Determining the constant at x=4}}
\begin{thm}\label{franel}
For distinct $a,b$ in $\mathcal B$ and
\[
 D_{ba}=\frac{H_b-H_a}{p},\qquad
 \lambda_{ba}=\frac12\left(\frac1{t_b}-\frac1{t_a}\right)
             =\frac{b-a}{2t_bt_a},
\]
equation \eqref{eq:common} holds with $D=D_{ba}$, $\lambda=\lambda_{ba}$ and $\delta=\Delta$. Thus, outside $\Delta=0$, every root of $\Hc$ is a simple zero of the error $D_{ba}\bmod p$.
\end{thm}
\begin{proof}
Write $u_b=Y_b'/Y_b=H_b'/H_b-p/(2t_b)$. Lemma \ref{invariant} gives
\[
 \Delta(2u_b'+u_b^2)+\Delta'u_b+x/4-2\equiv0\pmod{p^2}.
\]
We work with rational functions localized at denominators with nonzero reduction. Subtracting the cases $b,a$ and dividing by $p$, we obtain, with $E=(D_{ba}/\Hc)'-\lambda_{ba}$,
\[
 2\Delta\big(E'+(\Hc'/\Hc)E\big)+\Delta'E=0.
\]
Thus $S=\Hc E$ satisfies $2\Delta S'+\Delta' S=0$, or equivalently $(S/\Delta^h)'=0$.

The functions $H_b$ have poles of order at most $h$ at $b$. The expression $S=D_{ba}'-(\Hc'/\Hc)D_{ba}-\lambda_{ba}\Hc$ has poles of order at most $h+1$ at $a,b$ and at most simple poles at the other finite points. Since $S/\Delta^h$ is a $p$-th power, the orders of its poles are multiples of $p$. At the third root of $\Delta$ the order would be at most $h+1<p$, and away from the three roots at most one. Hence $(t_at_b)^pS/\Delta^h$ is a polynomial. At infinity $D_{ba}=O(x^{h-1})$ and $S=O(x^{h-2})$. The degree of the polynomial is at most $2p+h-2-3h=p-1$. Its derivative is zero, so
\[
 S=c\,\Delta^h/(t_at_b)^p.
\]

It suffices to compute $c$ when $b=4$, since the other pairs follow by subtraction. The coefficient of $t_4^{-h}$ in $D_{4a}$ is $-1$ modulo $p$, since $f_{p-1}=\sum_j\binom{p-1}j^3\equiv1$ and $\binom{2p-2}{p-1}/p\equiv-1$. Let $m$ be the order of $\Hc$ at $4$. We claim that $m=(1-\chi(-8))/2$. The coefficient of $t_4^{-h-1}$ in $S$ is then $h+m=-\chi(-8)/2$. On the other hand, $\Delta'(4)=-128=16(-8)$, so the same coefficient is $c\,\chi(-8)/(4-a)$. This gives $c=-(4-a)/2$.

To prove the claim, reverse the Franel recurrence to obtain $f_{p-1-j}=(-8)^{-j}f_j\bmod p$. Substituting $n=p+1-j$ in the recurrence for $b=4$ shows that $(-8)^jf_{p-1-j}$ satisfies the same recurrence for $1\le j\le p-1$, with initial value $1$. For $j=1$ we use the equation at $n=p$, in which the term $p^2f_p$ vanishes. If $\chi(-8)=-1$, the central term $f_h$ vanishes. If $\chi(-8)=1$ and $f_h=0$, reflection and the recurrence at $h+1$ would give both $f_{h+1}=-8f_{h-1}$ and $f_{h+1}=8f_{h-1}$, which is impossible by backward recurrence. In the vanishing case, $f_{h-1}\ne0$. Since $\Hc=\sum_{n=0}^h\binom{2n}nf_n t_4^{h-n}$, we obtain $m$. Lemma \ref{simple} completes the proof.
\end{proof}

\section{From the rational identity to the fourth power}
Define $s_b=x^p-b$, $\eta_b=(s_b-t_b^p)/p$ and the functions
\[
 Q_b=(1+p\eta_b/t_b^p)^{1/2}H_b,\qquad
 W=\sum_b w_b s_b Q_b,\qquad S_0=\sum_b w_b Q_b.
\]
We expand the root in the $p$-adic completion of $\Zp[x,1/\Delta]$. We have $S_0\equiv0\bmod p$.

\begin{lem}\label{W}
As a function, $W\equiv0\bmod p^2$.
\end{lem}
\begin{proof}
From $\sum w_bs_b=0$ and the binomial expansion we obtain
\[
 J:=W/p\bmod p=\sum_b w_b\big(s_bD_{b0}+\eta_b\Hc/2\big),
 \qquad D_{00}=0 .
\]
Theorem \ref{franel} implies $J'-(\Hc'/\Hc)J=0$. Indeed, $s_b\lambda_{b0}+\eta_b'/2=b/(2x)$ and $s_b\lambda_{b0}^p=b/(2x^p)$ modulo $p$, and $\sum w_b b=0$. These two equalities use $\eta_b'=x^{p-1}-t_b^{p-1}$ and $s_b\equiv t_b^p\bmod p$. Thus the cancellation occurs before evaluation at a point, even when $\Hc$ vanishes.

On the other hand, $s_bQ_b\equiv(t_b^p+3p\eta_b/2)H_b\bmod p^2$ is polynomial to this precision, since the polar part of $H_b$ vanishes modulo $p$. Hence $J$ is polynomial. Since $\deg\Hc=h<p$, $(J/\Hc)'=0$ rules out every finite pole of $J/\Hc$. At infinity $\deg J\le p+h-1$, so $J/\Hc$ is constant.

To determine this constant, observe that at infinity the infinite series $Y_b^\infty$ agree with $\mathcal A((x-4X)^{-1/2})$. Since $\sum w_b=\sum w_b b=0$,
\[
 \sum_b w_b s_b^{3/2}Y_b^\infty
 =Y_0^\infty x^{3p/2}\sum_b w_b
 \left(1-\frac{3b}{2x^p}+O(x^{-2p})\right)=O(x^{-(p+1)/2}).
\]
We take the branch of $s_b^{3/2}$ with leading term $x^{3p/2}$. Each omitted tail starts with the power $x^{-p-1/2}$. After removing the tails, the coefficient of $x^h$ in $W=\sum w_b s_b^{3/2}Y_b$ is $-\sum_b w_b a_{b,p}$.

We have $a_{b,p}\equiv2K_b\bmod p^2$. Indeed, $\binom{2p}p\equiv2$ by Vandermonde's identity and $U_{b,p}\equiv K_b$ for $b=4,0$ by the expressions $f_p$ and $\sum_j\binom pj^2\binom{2j}j$. For $b=36$ we apply \cite[Eq.~(1.8)]{gor} to $(-1)^n U_{36,n}$. The five multinomial coefficients have row sums $p$ and weighted column sums $2p$, with weights $1,1,1,1,2$. Every row with more than one nonzero entry contributes $p$, and the column conditions modulo $p$ rule out exactly one such row. The vertices reproduce $n=1$ with the same signs. Since $K_b=3-b/4$, the coefficient vanishes modulo $p^2$ and $J=0$.
\end{proof}

For $x=d+pv$ set $\tau=x-x^p$ and $\epsilon=\chi(d)$. Then $T_b(x)=\epsilon Q_b(1+\tau/s_b)^{1/2}$, since the squares agree after removing $F_b$ and the sign is fixed modulo $p$. Thus,
\begin{equation}\label{expand}
 \epsilon\Cc(x)=W+\tfrac32\tau S_0+
 \tfrac38\tau^2\sum_b w_b Q_b/s_b+
 \sum_{j\ge3}\binom{3/2}j\tau^j\sum_b w_b Q_b s_b^{1-j}.
\end{equation}

\section{Determination of the normal form}
\begin{proof}[Proof of Theorem \ref{main}]
All expansions after substitution of $x=d+pv$ are restricted series in $v$, meaning that their coefficients tend to zero $p$-adically. Moreover, $\tau(x)\equiv\tau(d)+pv\bmod p^2$. In \eqref{expand}, $W/p^2$ and $S_0/p$ are integral functions, so their reductions are constant on the disk. After division by $p^2$ we obtain a polynomial of degree at most two with quadratic coefficient
\[
 \tfrac38 H\sum_b\frac{w_b}{d-b}=\frac{432H}{\Delta(d)}.
\]
If $H=0$, then at $d$ all three $Q_b$ are multiples of $p^2$ and their derivatives are multiples of $p$ by Lemma \ref{invariant}. Throughout the disk $Q_b(d+pv)\in p^2\Zp\langle v\rangle$. Hence $\Cc(x)\equiv\Cc(d)\bmod p^3$.

Suppose now that $H=0$ and $p^3\mid\Cc(d)$. In \eqref{expand} only $W$ and $3\tau S_0/2$ remain modulo $p^4$. The former is affine to this precision because $W/p^2$ is integral. The latter uses $S_0(x)\equiv S_0(d)+pv S_0'(d)\bmod p^3$. Hence the quadratic coefficient of $g\bmod p$ is $3\epsilon S_0'(d)/(2p)$. Since $Q_b'(d)\equiv H_b'(d)\bmod p^2$, Lemma \ref{simple} and Theorem \ref{franel} give
\[
 \frac{S_0'(d)}p\equiv \sum_b w_b D_{b0}'(d)
 =\Delta(d)^h\sum_bw_b\lambda_{b0}(d)^p
 =\frac{576\chi(\Delta(d))}{\Delta(d)} .
\]
This gives the second row. The assertion on zeros follows from the next argument.
\end{proof}

\begin{prop}\label{normal}
Choose a lift of $A$ to $\Zp^\times$. There is a unique $c\in\Zp$ with $g'(c)=0$. For $s=-g(c)/A$, there is a bijective isometry $v\mapsto y$ of $\Zp$ such that $g(v)=A(y^2-s)$.
\end{prop}
\begin{proof}
The derivative has a unique simple root modulo $p$, so Hensel's lemma applies. In the expansion in powers of $v-c$ we have $g(v)-g(c)=A(v-c)^2(1+pL(v))$, with $L\in\Zp\langle v\rangle$. Take $y=(v-c)(1+pL(v))^{1/2}$ with the square root congruent to one. It has the form $v-c+pM(v)$ with $M$ restricted and integral, hence $1$-Lipschitz. This is an isometry, and the inverse equation can be solved by contraction. The derivative is a unit everywhere, so multiplicities are preserved. This is a one-dimensional version of the $p$-adic Morse lemma, cf.~\cite[Lemma 3.3]{morse}.
\end{proof}

\textbf{Computing the critical value.}
To determine $s\bmod p^k$, it suffices to know the first $e+k$ coefficients of $\Cc(d+pv)$ modulo $p^{e+k}$. The coefficient of $v^j$ is
\[
 p^j\sum_b w_b\chi(d(d-b))\sum_{n=0}^{p-1}
      \binom{1-n}{j}a_{b,n}(d-b)^{1-n-j}.
\]
The coefficients of degree $j\ge e+k$ vanish to this precision. The program applies Newton's method to $g'$ starting at $-B/(2A)\bmod p$. Changing the lift of $A$ multiplies $s$ by the square of a unit.

\section{Counting solutions to arbitrary precision}
For $k\ge1$ let $N_k$ be the number of $v\bmod p^k$ such that $\Cc(d+pv)\equiv0\bmod p^{e+k}$ in the quadratic cases of Theorem \ref{main}. Proposition \ref{normal} implies
\[
 \boxed{
 N_k=
 \begin{cases}
 p^{\lfloor k/2\rfloor}&s\equiv0\bmod p^k,\\
 2p^j&v_p(s)=2j<k,\quad \chi(s/p^{2j})=1,\\
 0&\text{otherwise}.
 \end{cases}}
\]
The first row requires $p^{\lceil k/2\rceil}\mid y$. In the second, $y/p^j$ has two possible residues modulo $p^{k-2j}$ by Hensel's lemma, each with $p^j$ extensions modulo $p^{k-j}$. This counts digits of $v$. To count arguments $x\bmod p^{e+k}$ within the disk, one must multiply by $p^{e-1}$.

\textbf{Two double roots of the reduction with different outcomes.}
We take representatives of $A$ between $1$ and $p-1$.
\begin{center}
\begin{tabular}{rrrrrrccc}
\toprule
$p$&$d$&$e$&$A$&$c\bmod p^3$&$s\bmod p^3$&$N_1$&$N_2$&$N_3$\\
\midrule
7 &6 &2&2&86&280&1&0&0\\
29&28&2&4&15692&19343&1&29&58\\
\bottomrule
\end{tabular}
\end{center}
In the first case $v_7(s)=1$. In the second, $19343=29^2\cdot23$ and $23\equiv9^2\bmod29$. Thus $N_k=58$ for every $k\ge3$ and there are exactly two zeros in $\mathbb Z_{29}$.

\textbf{Verification.}
The program \texttt{verificar.py} requires Python 3.9 or later. It evaluates the three identities \eqref{eq:common} after clearing denominators at the 23 primes between 5 and 97, using data obtained directly from binomial coefficients. Among 986 admissible classes it finds 889 quadratic reductions and 97 cases of constant valuation two. It checks 97\,164 direct evaluations for $p\le17$. In the 17 classes of \cite[\S{}9]{PG02} it recovers the quadratic coefficients and the nine classes with two simple roots. To compute $c,s\bmod p^k$ and the counts in one class, run, for example, \texttt{python -B verificar.py 29 28 6}.

The differential identity fixes the slope of the first error at double roots. The critical value $g(c)$ still depends on the class. The geometric origin of the particular part of the critical polynomial is studied in \cite{PG07,PG09}. Counts on a disk for a given prime do not provide a density of primes for a fixed argument.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935013}{10.5281/zenodo.25935013}. The archive README lists the scripts and gives the commands for reproducing the checks.


\begingroup\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{1pt}
\bibitem{gor} O. Gorodetsky. \emph{New representations for all sporadic Apéry-like sequences, with applications to congruences}. \arxiv{2102.11839}.
\bibitem{sun} Z.-H. Sun. \emph{Congruences concerning Legendre polynomials II}. \arxiv{1012.3898}.
\bibitem{sym} R. Álvarez-García and L. Schlechter. \emph{Analytic periods via twisted symmetric squares}. \arxiv{2110.02962}.
\bibitem{morse} R. Cluckers and A. Herremans. \emph{The fundamental theorem of prehomogeneous vector spaces modulo $p^m$}. \arxiv{math/0408139}.
\bibitem{PG02} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Exceptional Franel primes for a fixed gravitational orbit}. Research manuscript PG02.

\bibitem{PG03} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Landen's transformation, periods of the second kind and Sun's truncated sums}. Research manuscript PG03.

\bibitem{PG04} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{An Appell function on a K3 surface and the leading error in the square of an elliptic period}. Research manuscript PG04.

\bibitem{PG07} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{The Franel critical polynomial and an extension of the Gauss--Manin connection}. Research manuscript PG07.

\bibitem{PG09} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Relative periods of level six and Frobenius at the cusp}. Research manuscript PG09.

\end{thebibliography}
\endgroup
\end{document}